\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=27mm]{geometry}
\usepackage{microtype,booktabs,tabularx,enumitem,graphicx,placeins}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xcolor}
\usepackage[pdfstartview=,colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdfauthor={Sida He},pdftitle={Stability and Convergence of a Regularized Immersed Boundary Method under Dynamic Cartesian Refinement. Part II: General Prescribed Motion},pdfsubject={Research manuscript v0.1.1: moving geometry, prescribed rigid-body motion, numerical verification and Lean-checked algebra},pdfkeywords={immersed boundary, adaptive mesh refinement, Stokes, convergence, Lean, manufactured solution}}
\usepackage{fancyhdr}
\setlist{nosep,leftmargin=*}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}

\newcommand{\eps}{\varepsilon}

\newcommand{\curl}{\operatorname{curl}}
\newcommand{\divg}{\operatorname{div}}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ip}[2]{\left(#1,#2\right)}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\dual}[2]{\left\langle#1,#2\right\rangle}

\DeclareMathOperator*{\esssup}{ess\,sup}

\title{Stability and Convergence of a Regularized Immersed Boundary Method\protect\\under Dynamic Cartesian Refinement.\protect\\Part II: General Prescribed Motion}
\author{Sida He\\[3pt]
\small Huawei Technologies Co., Ltd.\\
\small\href{mailto:hesida1@huawei.com}{\texttt{hesida1@huawei.com}}\\
\small ORCID: \href{https://orcid.org/0000-0003-0849-6592}{0000-0003-0849-6592}}
\date{27 October 2026\\\small Research preprint, version 0.1.1}
\begin{document}
\maketitle
\noindent{\small\textbf{Disclosure:} Primarily AI-generated text. The author reports no understanding of the proofs; see the disclosure at the end of this manuscript.}\par\medskip
\begin{abstract}
We study a regularized immersed boundary discretization of unsteady Stokes flow around a rigid body with prescribed translation and rotation. The interface may change its position and orientation, while remaining uniformly separated from the outer wall. The fluid spaces are conforming, exactly divergence free, and constructed on fixed physical Cartesian grids with a retained coarse space and arbitrarily changing local enrichments. The method uses regularized surface-moment constraints, backward Euler time stepping, and current-space orthogonal projection. We construct a time-dependent coarse lifting that satisfies every discrete rigid-velocity constraint exactly. A moving collar approximation has a small spatial error in $H^1$ and a small Eulerian time-derivative error in $L^2$, although its time derivative need not be accurate in $H^1$. This distinction permits a quantitative convergence proof without a restriction coupling the time step to the number of mesh changes. A shifted-interface trace estimate accounts for the motion of the reaction surface during each time step and for physical slip between time nodes. Under stated piecewise regularity and an $L^2$ interface-reaction assumption, the energy error is bounded by the square roots of the retained coarse size, regularization width, surface-panel size, and maximum time step, together with a specified load-consistency error. The analysis assumes exact integration and does not prove adaptive optimality or cover fluid-driven motion. Manufactured moving-ellipse computations and a Lean algebraic companion test specified implementation and proof components.
\end{abstract}

\section{Introduction and contribution}\label{sec:introduction}
Regularized immersed boundary (IB) methods couple a fluid velocity on a background grid to an independently represented interface \citep{peskin2002}. Part~I of this series \citep{parti2026} analyzed a conforming realization under dynamic Cartesian refinement for fixed geometric interfaces, including a circular disk with prescribed angular velocity. This paper allows the rigid interface itself to translate and rotate. In particular, rotation of a noncircular body changes the constrained velocity space even if the Cartesian mesh is left unchanged.

The required extension is not obtained by flattening a neighborhood of the entire swept interface. Such a neighborhood need not shrink to the instantaneous boundary and may exclude legitimate fluid velocities. Instead, our comparison function is flattened near the current interface and changes continuously in time. Its Eulerian time derivative generally fails to approximate the exact derivative in $H^1$. We prove that its error does tend to zero in the bulk $L^2$ norm, which is sufficient for the energy argument. Orthogonality against the current test space then removes an explicit sum of mesh-change defects, even though the previous comparison function is not in the current constraint space.

There is substantial prior convergence theory for IB methods. Mori established velocity convergence for periodic Stokes flow and a small-amplitude dynamic problem \citep{mori2008}; Liu and Mori analyzed discrete-delta accuracy and stationary Stokes velocity and pressure convergence \citep{liumori2012,liumori2014}. Li, Pan, and Ruiz-\'{A}lvarez treated stationary Stokes discretizations with prescribed outer boundary velocity \citep{lipan2025}. The moving-particle analysis of Milewski and Peskin \citep{milewski2025} concerns a different, codimension-two elastic coupling with a fixed physical mollifier width. These results do not constitute a convergence proof for the present moving codimension-one velocity constraints with shrinking regularization and changing Cartesian enrichments.

Prescribed rigid motion in fictitious-domain multiplier formulations is established \citep{glowinski1997}, as are constrained rigid-body IB operators \citep{kallemov2016}. Adaptive IB implementations include the work of Roma, Peskin, and Berger \citep{roma1999} and the dynamically adaptive DLM--IB framework of Zeng, Bhalla, and Shen \citep{zeng2022}. Regularization estimates and adaptive regularized elliptic methods provide neighboring analytical tools \citep{heltai2020,heltai2023}; optimal adaptive fictitious-domain convergence is also known in an elliptic setting \citep{berrone2019}. The present theorem is for a specified conforming method, not a proof for these fluid solvers or an adaptive-optimality result.

Moving-domain Stokes stability and convergence also predate this work. Eulerian unfitted methods extend previous-time values to newly occupied fluid regions \citep{lehrenfeld2019}. Burman, Frei, and Massing analyze stabilized Eulerian time stepping for moving-domain Stokes flow \citep{burman2022moving}; von Wahl, Richter, and Lehrenfeld study a related unfitted mixed method including geometric approximation \citep{vonwahl2022}. Evolving-space theory identifies the transport and compatibility questions of time-dependent function spaces \citep{alphonse2015,djurdjevac2023}. ALE Stokes error analysis includes optimal convergence estimates \citep{rao2025}, and recent Piola-based space-time DG work treats divergence-free moving-domain spaces without spatial/time partition restrictions \citep{beirao2026}. Our method stays in physical Eulerian coordinates and imposes regularized surface moments on global background velocities. The claimed contribution is the concrete moving-collar recovery and its use with arbitrarily changing retained-coarse Cartesian spaces, not a first convergence theorem for moving domains. Likewise, stable mesh transfer and projection-change errors are established topics \citep{brenner2014,lundquist2021,gawlik2015}.

Computational IB studies motivate the interface and motion distinctions. He et al.\ \citep{he2022multiphase} introduced pressure-boundary treatment to reduce spurious penetration through thin structures in two-phase flow. The prescribed heave and pitch studied by Zheng et al.\ \citep{zheng2024swimmers} genuinely change the immersed plate's geometry, unlike fixed-disk rotation. Their free surface and nonlinear flow are beyond the present Stokes model. Fixed-geometry IB applications include backward-facing-step LES \citep{yang2021step} and airfoil flow-transition calculations \citep{chen2025airfoil}; flexible-canopy simulations \citep{he2022canopy} illustrate the additional structural dynamics excluded from this rigid-body series. These method and application connections do not serve as mathematical premises for the proofs.

The analysis makes four structural choices explicit. Velocities are curls of conforming Cartesian bicubic Hermite streamfunctions. The full coarse space is retained while local enrichments may be added or removed at every step. Interface constraints are exact surface moments of an exact convolution. The continuous target is a sufficiently regular Eulerian Stokes solution with a square-integrable interface reaction and a prescribed interior extension. Under these assumptions we prove feasibility, unconditional driven stability, moving-interface slip control, and an energy-error estimate independent of the number of refinement events. The square-root temporal term accounts for interface displacement and piecewise smooth fields; it is not an assertion that backward Euler cannot converge faster on smoother problems.

\section{Prescribed geometry and the Eulerian problem}\label{sec:setting}
Let $\Omega=(0,1)^2$ and let $B_*\subset\R^2$ be a bounded simply connected reference body with connected $C^6$ boundary. Write
\begin{equation}\label{eq:rigid}
 B(t)=c(t)+Q(\theta(t))B_*,\quad \Gamma(t)=\partial B(t),\quad
 F(t)=\Omega\setminus\overline{B(t)},\quad
 b(t,x)=\dot c(t)+\omega(t)J(x-c(t)),
\end{equation}
where $Q(\theta)$ is the planar rotation matrix, $J(x_1,x_2)=(-x_2,x_1)$, and $\omega=\dot\theta$. Assume $c,\theta\in C^2([0,T])$ and
$\dist(\overline{B(t)},\partial\Omega)\ge d_*>0$ for every $t$. All motion and geometry constants below may depend on these fixed data. They do not depend on a mesh history. This is one prescribed rigid body; there is no equation determining $c$ or $\theta$ from fluid forces.

All velocities are expressed at physical Eulerian points $x$. Set
\begin{equation}\label{eq:U}
 U=\{v\in H^1_0(\Omega)^2:\divg v=0\},\quad
 \norm v_U=\norm{\nabla v}_{L^2(\Omega)},\quad
 a(v,z)=\nu\ip{\nabla v}{\nabla z},\quad \nu>0.
\end{equation}
The bulk inner product and norm are denoted by $(\cdot,\cdot)$ and $\norm\cdot_0$. Define $V(t)=\{v\in U:\gamma_t v=0\}$, where $\gamma_t$ is the trace on $\Gamma(t)$. Unlike $U$, this constrained space changes with time.

We consider a sufficiently regular target velocity satisfying
\begin{equation}\label{eq:continuous}
 u(t)\in U,\qquad \gamma_t u(t)=b(t)|_{\Gamma(t)},\qquad
 (\partial_tu(t),v)+a(u(t),v)=\dual{f(t)}v\quad(v\in V(t)).
\end{equation}
For the quantitative theorem we assume the stronger reaction identity
\begin{equation}\label{eq:traction}
 (\partial_tu(t),v)+a(u(t),v)
 +\int_{\Gamma(t)}\lambda(t)\cdot\gamma_t v\,ds
 =\dual{f(t)}v\qquad(v\in U),
\end{equation}
with $\int_0^T\norm{\lambda(t)}_{L^2(\Gamma(t))}^2dt<\infty$.
The sign of $\lambda$ is defined by this identity. This is an assumption on the continuous reaction, not a uniform stability assumption on discrete multiplier rows. The pressure has been eliminated from the test space. No pressure or multiplier error estimate is asserted.

Equation~\eqref{eq:continuous} is the weak form of Eulerian unsteady Stokes flow, not a material-derivative equation. The transport calculus for evolving Hilbert spaces and the additional incompressibility issues in moving-domain fluid spaces are developed in \citet{alphonse2015,djurdjevac2023}. We do not invoke those existence results to infer the piecewise smoothness required here. The convergence theorem is conditional on a target solution with the explicitly stated regularity. Its comparison and lifting constructions are proved below.

The background-domain formulation must specify the solid interior. To represent the prescribed rigid velocity there, take $u_0=b(0)$ in $B(0)$ and, with interior pressure chosen to be zero, take
\begin{equation}\label{eq:interior-force}
 f_B(t,x)=\partial_t b(t,x)
 =\ddot c(t)+\dot\omega(t)J(x-c(t))-\omega(t)J\dot c(t).
\end{equation}
Since $\Delta b=0$ and $\divg b=0$, this gives the rigid interior solution. The difference from any other sufficiently regular interior solution has zero initial and boundary data. Its energy identity on $B(t)$ has no boundary transport contribution, since that difference vanishes on $\Gamma(t)$, and implies uniqueness. Thus the exterior restriction is the intended fluid solution. Formula~\eqref{eq:interior-force} is not the material rigid acceleration: a centrifugal term must not be inserted into this Eulerian Stokes model. The prescribed interior load is a modeling device, not an external force on a freely moving solid.

Choose a nonnegative, even $\rho\in C_c^\infty(\R^2)$, supported in the unit ball, with $\int\rho=1$, and set $\rho_\eps(x)=\eps^{-2}\rho(x/\eps)$. For the zero extension $Ev$ of $v\in U$, define
\begin{equation}\label{eq:J}
 J_{\eps,t}v=\gamma_t(\rho_\eps*Ev),\qquad
 b_{\eps,t}(v,\mu)=\int_{\Gamma(t)}\mu\cdot J_{\eps,t}v\,ds.
\end{equation}
This exact-convolution operator retains the interpolation/spreading adjoint pairing of regularized IB methods \citep{peskin2002}. Its integrals are not replaced by marker sampling in the analysis. Let $\mathcal P$ be an arclength partition of $\Gamma(t)$, let $\ell$ be its largest panel length, and let $\Pi_{\mathcal P}$ be the $L^2$ projector onto vector-valued panel constants. The inhomogeneous discrete constraint is
\begin{equation}\label{eq:constraint}
 \Pi_{\mathcal P}(J_{\eps,t}u_h-b(t))=0.
\end{equation}
Regularization width, panel partition and Cartesian enrichment may change independently at each time node. A bar denotes the maximum width used in the entire computation, including initialization.

\section{Nodal and moving-interface trace estimates}\label{sec:trace}
\begin{lemma}[Uniform trace and moment defect]\label{lem:trace}
For sufficiently small $\eps$, uniformly in $t\in[0,T]$,
\begin{align}
 \norm{J_{\eps,t}v}_{H^{1/2}(\Gamma(t))}&\le C\norm v_U,\label{eq:regularized-trace}\\
 \norm{\gamma_t v-J_{\eps,t}v}_{L^2(\Gamma(t))}&\le C\sqrt\eps\norm v_U.\label{eq:trace-regularization}
\end{align}
If $\Pi_{\mathcal P}J_{\eps,t}v=0$, then
\begin{equation}\label{eq:trace-nodal}
 \norm{\gamma_t v}_{L^2(\Gamma(t))}
 \le C(\sqrt\eps+\sqrt\ell)\norm v_U.
\end{equation}
\end{lemma}
\begin{proof}
Zero extension is bounded $H^1_0(\Omega)\to H^1(\R^2)$; convolution is uniformly $H^1$ bounded. The trace theorem yields the first estimate. For $q=Ev-\rho_\eps*Ev$, the first-order mollification estimate gives $\norm q_{L^2}\le C\eps\norm v_U$, whereas $\norm q_{H^1}\le C\norm v_U$. The multiplicative trace inequality on a fixed tubular neighborhood, transported by the rigid map, gives
\[
 \norm{\gamma_tq}_{L^2(\Gamma(t))}^2
 \le C\norm q_{L^2(\R^2)}\norm q_{H^1(\R^2)}.
\]
For these standard ingredients see \citet[Theorems 3.18--3.19, Theorem 3.10(iii), and Lemma 12.15]{ern2021} and \citet[Lemmas 3--4]{heltai2020}. The face trace inequality is transferred through smooth charts; all chart constants are uniform because the interfaces are rigid images of one fixed curve. The same argument was used for fixed geometry in Part~I \citep{parti2026}.

On a panel $I$ with length $\ell_I$ and average $z_I$, the fractional Poincare calculation is
\[
 \int_I|z-z_I|^2=\frac1{2\ell_I}\int_I\int_I|z(s)-z(r)|^2\,ds\,dr
 \le\frac{\ell_I}{2}\int_I\int_I
          \frac{|z(s)-z(r)|^2}{|s-r|^2}\,ds\,dr.
\]
This is the one-dimensional case of \citet[Lemma 3.26]{ern2021}. Summation gives $\norm{(I-\Pi_{\mathcal P})z}_{L^2}\le C\sqrt\ell\norm z_{H^{1/2}}$. Apply it to $J_{\eps,t}v$, whose panel averages vanish, and use the triangle inequality.
\end{proof}

\begin{lemma}[Trace at a displaced rigid interface]\label{lem:moving-trace}
For $s,t\in[0,T]$ and $v\in U$, let
$R_{s,t}(x)=c(s)+Q(\theta(s))Q(\theta(t))^T(x-c(t))$. Then
\begin{equation}\label{eq:shifted-trace}
 \norm{(\gamma_s v)\circ R_{s,t}-\gamma_t v}_{L^2(\Gamma(t))}
 \le C\sqrt{|s-t|}\norm v_U.
\end{equation}
Consequently, if $v$ satisfies homogeneous regularized moments at $t$,
\begin{equation}\label{eq:trace-moving}
 \norm{\gamma_s v}_{L^2(\Gamma(s))}
 \le C(\sqrt\eps+\sqrt\ell+\sqrt{|s-t|})\norm v_U.
\end{equation}
\end{lemma}
\begin{proof}
Set $W=Ev\circ R_{s,t}-Ev$ on $\R^2$. Rigid maps preserve measure and have orthogonal derivatives, so $\norm W_{H^1}\le2\norm{Ev}_{H^1}$. Differentiating the rigid path between $t$ and $s$ first for smooth $Ev$ gives
\[
 \norm W_{L^2(\R^2)}\le C|s-t|\norm{Ev}_{H^1(\R^2)}.
\]
Indeed the derivative is a bounded translation plus rotation generator dotted with $\nabla Ev$ at the transformed point. Its coefficients are bounded on the inverse images of the bounded support of $Ev$, uniformly over the prescribed trajectory. Integrate along the path, change variables by the rigid map, and extend by density to $H^1$ functions. The multiplicative trace estimate from the preceding proof now gives \eqref{eq:shifted-trace}. Composition of Sobolev traces with a smooth rigid map is justified by the same density argument. Arc length is preserved, and \eqref{eq:trace-moving} follows from \eqref{eq:trace-nodal}.
\end{proof}

The square root in \eqref{eq:shifted-trace} includes tangential as well as normal displacement; the proof does not assume that material interface points move along normal rays. It gives a consistency cost depending on elapsed physical time, not on the number of refinement events. The related thin-strip estimates in moving-domain Eulerian methods \citep{burman2022moving} motivate tracking interface motion separately, but the rigid-map trace argument above is supplied explicitly.

The quantity being controlled is the physical trace of a reconstructed velocity. This matters when algebraic boundary equations alone do not expose leakage. The explicit pressure-boundary remedy of \citet{he2022multiphase} addresses such penetration in a different two-phase finite-difference IB algorithm; it is a computational motivation, not an ingredient of the present trace proof.

\section{A moving comparison family on a fixed Cartesian grid}
\label{sec:moving-approximation}

\subsection{The retained coarse space}
For $h=1/M$, let $\mathcal T_h$ be the uniform square grid on
$\Omega=(0,1)^2$. Let $S_h\subset H^2_0(\Omega)$ be its clamped
bicubic Hermite space. On each cell the polynomials belong to
$\mathbb Q_3$, and the nodal degrees of freedom are the value,
$\partial_x$, $\partial_y$, and $\partial_{xy}$. Shared degrees of
freedom give $C^1$ conformity; the boundary degrees of freedom vanish.
This is the Cartesian Bogner--Fox--Schmit construction
\citep{bfs2020}. If a coarse cell $K$ is divided into four equal
squares, let $B_h(K)$ be the space of $C^1$ piecewise bicubics clamped
on $\partial K$, extended by zero outside $K$. Its four degrees of
freedom are the Hermite data at the center of $K$. For an arbitrary
set of enriched cells $\mathcal A$, define
\begin{equation}\label{eq:moving-cartesian-space}
 S_{h,\mathcal A}=S_h+\sum_{K\in\mathcal A}B_h(K),
 \qquad X_{h,\mathcal A}=\curl S_{h,\mathcal A},
 \qquad \curl\psi=(\partial_y\psi,-\partial_x\psi).
\end{equation}
Thus $X_{h,\mathcal A}\subset U$, with exact distributional
incompressibility. Every configuration contains the full coarse space
$\curl S_h$. The construction specifies a conforming local enrichment;
it is not identified with all hanging-node Cartesian implementations.

Write $I_h$ for the coarse Hermite interpolant. The estimates needed
below are the standard fixed-grid bounds
\begin{equation}\label{eq:moving-hermite-estimates}
 \norm{I_h\varphi-\varphi}_{H^j(\Omega)}
 \le C h^{4-j}\norm\varphi_{H^4(\Omega)},
 \qquad j=1,2,
 \qquad \varphi\in H^4(\Omega)\cap H^2_0(\Omega).
\end{equation}
The mixed-derivative nodal values are well defined at this regularity.
No $H^3$ interpolation assertion involving those point values is used.

For each time $t$, let $Z_{h,\mathcal A,\eps,\mathcal P}(t)$ denote
the subspace of $X_{h,\mathcal A}$ whose regularized moments on
$\Gamma(t)$ vanish for every multiplier in the panel space
$\Lambda_{\mathcal P}(t)$. All moments in this definition are exact
integrals. Let $\bar\eps$ bound every regularization width in a run,
and define
\begin{align}
 D_h(t)&=\bigcup\{K\in\mathcal T_h:
       K\cap\{x:\dist(x,\Gamma(t))\le\bar\eps\}\ne\varnothing\},
       \label{eq:moving-collar-cells}\\
 K_h(t)&=\{v_h\in\curl S_h:v_h=0\text{ on }D_h(t)\}.
       \label{eq:moving-common-core}
\end{align}
Compact support of the regularizing kernel implies
\begin{equation}\label{eq:moving-common-inclusion}
 K_h(t)\subset V(t)\cap Z_{h,\mathcal A,\eps,\mathcal P}(t)
 \quad\text{for every }\mathcal A,\mathcal P,
 \quad 0<\eps\le\bar\eps.
\end{equation}
Only the velocity is zero on these cells. The streamfunction may take
a nonzero constant on the immersed collar, retaining the circulation
mode of the multiply connected fluid region. The spaces $K_h(t)$
depend on time. They are not asserted to have a useful fixed
intersection over the entire trajectory.

\subsection{Regularity and the moving streamfunction trace}
For a piecewise smooth field, define
\[
 \mathcal M_t(v)=\norm v_{W^{3,\infty}(B(t))}
                  +\norm v_{W^{3,\infty}(F(t))}.
\]
The quantitative analysis assumes
\begin{equation}\label{eq:moving-recovery-regularity}
 \begin{gathered}
 w\in H^1(0,T;L^2(\Omega)^2),\qquad w(t)\in V(t),\\
 M_0=\esssup_{t\in(0,T)}\mathcal M_t(w(t))<\infty,
 \qquad m_1(t)=\mathcal M_t(\partial_t w(t))\in L^2(0,T).
 \end{gathered}
\end{equation}
Here $\partial_t$ is the Eulerian derivative at a fixed spatial point.
Its restrictions to the two phases are meant in the Sobolev sense.
It is not assumed to belong to $V(t)$ or even to global
$H^1(\Omega)^2$. A moving interface generally produces a jump in this
derivative. In particular, piecewise spatial regularity of a material
derivative must not be substituted for the Eulerian assumption in
\eqref{eq:moving-recovery-regularity} without accounting for the
additional spatial derivative in the transport term.

There is a unique normalized clamped streamfunction $\psi(t)$ with
$\curl\psi(t)=w(t)$. On the square it can be written as
\begin{equation}\label{eq:moving-streamfunction}
 \psi(t,x,y)=\int_0^y w_1(t,x,s)\,ds.
\end{equation}
The divergence constraint and outer zero trace give
$\partial_x\psi=-w_2$, $\partial_y\psi=w_1$, and
$\psi\in H^2_0(\Omega)$. The same identities after weak time
differentiation show
$\psi\in H^1(0,T;H^1(\Omega))$ and
$\nabla\psi_t=(-w_{2,t},w_{1,t})$.
The streamfunction and its time derivative are separately
$W^{4,\infty}$ in the two phases, with norms bounded by
$C\mathcal M_t(w)$ and $C m_1(t)$, respectively.

Because $\nabla\psi=0$ on the connected interface, there is a scalar
$c_\psi(t)$ such that $\psi|_{\Gamma(t)}=c_\psi(t)$.
This scalar has an $H^1(0,T)$ representative and satisfies
\begin{equation}\label{eq:moving-constant-derivative}
 c_\psi'(t)=\psi_t|_{\Gamma(t)}.
\end{equation}
To justify the moving trace derivative, one may pull back by a smooth
fixed-box flow equal to the prescribed rigid motion near the body.
Such a flow is generated by the compactly supported solenoidal lift
constructed in Lemma~\ref{lem:moving-lift}. Composition of
$\psi\in H^1_tH^1_x\cap L^\infty_tH^2_x$ with this flow has weak
derivative $(\psi_t+g\cdot\nabla\psi)$ composed with the flow, in
$L^2_tH^1_x$. This chain rule follows first for smooth functions and
then by approximation in $H^1_tH^1_x\cap L^2_tH^2_x$; the
$L^\infty_tH^2_x$ bound is used only for uniform estimates.
The continuous $H^1$ trace
map on the fixed interface commutes with that weak derivative.
Since $\nabla\psi|_{\Gamma(t)}=0$, the transport term has zero trace,
which proves \eqref{eq:moving-constant-derivative}.

Let $d(t,x)$ be signed distance to $\Gamma(t)$ in a uniform tubular
neighborhood. The smooth collision-free rigid trajectory gives a
time-independent tubular radius and uniformly bounded spatial
derivatives through the order used below. Near the interface,
\begin{equation}\label{eq:moving-distance-transport}
 d_t+b(t,x)\cdot\nabla d=0.
\end{equation}
Indeed, rigid transformations preserve signed distance. In particular
$\norm{d_t}_{W^{4,\infty}}$ is uniformly bounded. With
$q=\psi-c_\psi(t)$, normal integration on either side of the
interface gives
\begin{equation}\label{eq:moving-quadratic-vanishing}
 \begin{aligned}
 |q|&\le C|d|^2\mathcal M_t(w),&
 |\nabla q|&\le C|d|\mathcal M_t(w),\\
 |q_t|&\le C|d|m_1(t),&
 |\nabla q_t|&\le C m_1(t).
 \end{aligned}
\end{equation}
The second line follows from \eqref{eq:moving-constant-derivative};
it does not require $w_t$ to vanish on the moving interface.

\subsection{A constructive approximation with an Eulerian derivative bound}
\begin{lemma}[Moving common recovery]\label{lem:moving-recovery}\label{lem:collar}
Assume \eqref{eq:moving-recovery-regularity}. For $h+\bar\eps$
sufficiently small, put
$\delta=4(\bar\eps+\sqrt2h)$.
There is an explicitly constructed trajectory
$z_h(t)=Q_h(t)w(t)\in K_h(t)$ such that
\begin{align}
 \esssup_t\norm{z_h(t)-w(t)}_U
     &\le C\sqrt\delta\,M_0,\label{eq:collar-rate}\\
 \esssup_t\norm{z_h(t)-w(t)}_0
     &\le C\delta^{3/2}M_0,\label{eq:moving-recovery-L2}\\
 \norm{\partial_t(z_h-w)}_{L^2(0,T;L^2)}
     &\le C\sqrt\delta\,
          \bigl(\norm{m_1}_{L^2(0,T)}+\sqrt T M_0\bigr).
          \label{eq:collar-time}
\end{align}
The constant is independent of all enrichment sets, panel partitions,
individual regularization widths, and their numbers of changes.
It may depend on the prescribed trajectory, its clearance from the
outer boundary, and the fixed geometry. The trajectory $z_h$ belongs
to $H^1(0,T;\curl S_h)$.
\end{lemma}
\begin{proof}
Choose $\chi\in C_c^\infty(\mathbb R)$ equal to one for $|s|\le1$
and zero for $|s|\ge2$. For $2\delta$ smaller than the uniform tubular
radius and the outer clearance, define
\begin{equation}\label{eq:moving-flattening}
 \psi_\delta(t,x)=\psi(t,x)-\chi(d(t,x)/\delta)q(t,x)
\end{equation}
in the tube, and set $\psi_\delta=\psi$ elsewhere. It equals
$c_\psi(t)$ throughout $|d|\le\delta$, preserves the outer clamped
condition, and removes all original interface derivative jumps.
Thus $\psi_\delta(t)\in H^4(\Omega)\cap H^2_0(\Omega)$.

The support of $\psi_\delta-\psi$ has area $O(\delta)$.
By \eqref{eq:moving-quadratic-vanishing}, its derivatives of orders
zero, one, and two are bounded by
$C\delta^2\mathcal M_t(w)$,
$C\delta\mathcal M_t(w)$, and $C\mathcal M_t(w)$.
Fourth derivatives on the transition strip are bounded by
$C\delta^{-2}\mathcal M_t(w)$. Consequently,
\begin{equation}\label{eq:moving-flattening-spatial-bounds}
 \begin{aligned}
 \norm{\psi_\delta-\psi}_{H^1}&\le
                 C\delta^{3/2}\mathcal M_t(w),\\
 \norm{\psi_\delta-\psi}_{H^2}&\le
                 C\sqrt\delta\,\mathcal M_t(w),\\
 \norm{\psi_\delta}_{H^4}&\le
                 C(1+\delta^{-3/2})\mathcal M_t(w).
 \end{aligned}
\end{equation}
For example, four cutoff derivatives multiply $q=O(d^2)$, and three
cutoff derivatives multiply $\nabla q=O(d)$; both contributions have
size at most $C\delta^{-2}\mathcal M_t(w)$ in the strip.

The Eulerian time derivative must include the moving-cutoff term:
\begin{equation}\label{eq:moving-flattening-time-formula}
 \partial_t(\psi_\delta-\psi)
 =-\chi(d/\delta)q_t
   -\delta^{-1}\chi'(d/\delta)d_tq.
\end{equation}
The first spatial derivatives of this expression are bounded by
$C(m_1(t)+M_0)$ on a strip of area $O(\delta)$, using
\eqref{eq:moving-quadratic-vanishing} and the uniform distance bounds.
Its zeroth derivative is bounded by
$C\delta(m_1(t)+M_0)$. Moreover, the fourth spatial derivatives of
$\psi_{\delta,t}$ are bounded by
$C\delta^{-3}(m_1(t)+M_0)$ on the transition strip. The worst terms
are four spatial cutoff derivatives times $q_t=O(\delta)$, and the
fourth derivative of $\delta^{-1}\chi'(d/\delta)d_tq$, whose most
singular factor has size $\delta^{-5}q=O(\delta^{-3})$.
Away from the strip, $\psi_{\delta,t}$ is either $\psi_t$ or the
spatial constant $c_\psi'$. Therefore
\begin{equation}\label{eq:moving-flattening-time-bounds}
 \begin{aligned}
 \norm{\partial_t(\psi_\delta-\psi)}_{H^1}
     &\le C\sqrt\delta\,(m_1(t)+M_0),\\
 \norm{\psi_{\delta,t}}_{H^4}
     &\le C(1+\delta^{-5/2})(m_1(t)+M_0).
 \end{aligned}
\end{equation}
These identities hold as weak time derivatives as well: the original
moving-interface jumps have been removed in an open tube, and the
right-hand side of \eqref{eq:moving-flattening-time-formula} is in
$L^2_tH^4_x$ after adding $\psi_t$.

Define
\begin{equation}\label{eq:moving-Q-definition}
 z_h(t)=Q_h(t)w(t)=\curl I_h\psi_\delta(t).
\end{equation}
Every coarse cell meeting the $\bar\eps$ tube is contained in the
$\bar\eps+\sqrt2h$ tube. The latter lies strictly inside
$|d|<\delta$, where $\psi_\delta$ is constant. Exact constant
reproduction by $I_h$ gives $z_h(t)\in K_h(t)$.

Apply \eqref{eq:moving-hermite-estimates} and
\eqref{eq:moving-flattening-spatial-bounds}. The velocity $H^1$ and
$L^2$ errors are bounded, respectively, by
\[
 C\bigl(\sqrt\delta+h^2(1+\delta^{-3/2})\bigr)M_0,
 \qquad
 C\bigl(\delta^{3/2}+h^3(1+\delta^{-3/2})\bigr)M_0.
\]
Since $\delta\ge4\sqrt2h$, these imply
\eqref{eq:collar-rate}--\eqref{eq:moving-recovery-L2}.
Only the fixed interpolant $I_h$ commutes with time differentiation.
Using its $H^1$ estimate on $\psi_{\delta,t}$ gives
\[
 \norm{\partial_t(z_h-w)}_0
 \le C\bigl(\sqrt\delta+h^3(1+\delta^{-5/2})\bigr)
                       (m_1(t)+M_0)
 \le C\sqrt\delta\,(m_1(t)+M_0).
\]
Integration proves \eqref{eq:collar-time}.
The bounds also give $\psi_\delta\in H^1_tH^4_x$ for fixed
$h,\bar\eps$, hence the asserted finite-dimensional $H^1$ trajectory.
Changes in the set of cells in \eqref{eq:moving-collar-cells} do not
introduce jumps in this trajectory.
\end{proof}

In particular, the estimate is for
$\partial_t(Q_h(t)w(t)-w(t))$. The generally false identity
$\partial_t(Q_h(t)w(t))=Q_h(t)\partial_t w(t)$ is not used.
Nor is convergence of this derivative in the $U$ norm asserted.

\begin{lemma}[Time modulus across a moving interface]
\label{lem:moving-time-modulus}
Under \eqref{eq:moving-recovery-regularity}, $w$ has a continuous
$U$-valued representative and, for $0\le s<t\le T$,
\begin{equation}\label{eq:moving-time-modulus}
 \norm{w(t)-w(s)}_U
 \le C\sqrt{t-s}\,M_0+C\int_s^t m_1(r)\,dr
 \le C\sqrt{t-s}\bigl(M_0+\norm{m_1}_{L^2(0,T)}\bigr).
\end{equation}
\end{lemma}
\begin{proof}
The rigid boundary travels a distance at most $L(t-s)$ during
$[s,t]$, with a fixed trajectory-dependent $L$. Its swept set is
contained in the $L(t-s)$ tube of $\Gamma(s)$. For sufficiently
small $t-s$, that tube has area at most $C(t-s)$.
Outside this tube, a fixed spatial point stays in the same phase
throughout the interval. There the weak fundamental theorem of
calculus and the piecewise bound on $\nabla w_t$ give a gradient
difference bounded by $C\int_s^t m_1(r)\,dr$. On the tube, each
endpoint gradient is bounded by $CM_0$, so its contribution to the
$L^2$ gradient norm is at most $C\sqrt{t-s}M_0$.
This proves the first inequality for almost every pair of times.
For larger intervals it follows after enlarging the constant from the
uniform $U$ bound. Cauchy--Schwarz proves the second inequality, which
also supplies the continuous representative and extends the result to
all times. The existing $H^1_tL^2_x$ representative agrees with it.
\end{proof}

\section{A common coarse lifting of general prescribed rigid motion}
\label{sec:moving-lifting}

Using $J(x_1,x_2)=(-x_2,x_1)$ from \eqref{eq:rigid}, set
$v_b(t)=c'(t)$ and $\omega(t)=\theta'(t)$, and write the prescribed
rigid velocity as
\begin{equation}\label{eq:general-rigid-velocity}
 b(t,x)=v_b(t)+\omega(t)J(x-c(t)).
\end{equation}
No symmetry of the reference body is needed. The positive clearance
of the entire trajectory permits a fixed, smooth, compactly supported
cutoff $\chi_*\in C_c^5(\Omega)$ (which may be chosen $C^\infty$)
which is one on a neighborhood
of the swept closed body
$\bigcup_{0\le t\le T}\overline{B(t)}$.
Choose $r_g>0$ such that this neighborhood contains the entire
$r_g$ neighborhood of that swept set. Define
the fixed origin $x_*=(1/2,1/2)$, set $X=x-x_*$, and put
\begin{equation}\label{eq:general-rigid-lift}
 \begin{aligned}
 \beta(t)&=v_b(t)-\omega(t)J(c(t)-x_*),\\
 p_b(t,x)&=\beta_1(t)X_2-\beta_2(t)X_1
                    -\frac{\omega(t)}2|X|^2,\\
 \Psi_g(t,x)&=\chi_*(x)p_b(t,x),
 &g(t)&=\curl\Psi_g(t),
 &g_h(t)&=\curl I_h\Psi_g(t).
 \end{aligned}
\end{equation}
The sign of the quadratic term follows from the convention
$\curl\psi=(\partial_y\psi,-\partial_x\psi)$.
Indeed, $\curl p_b=\beta+\omega JX=b$. We fix this additive
normalization of the quadratic streamfunction: changing its constant
before multiplying by $\chi_*$ changes the lift outside the plateau.
Both lifts are solenoidal and outer-zero. The discrete lift belongs
to the same fixed coarse space $\curl S_h$ at every time.

\begin{lemma}[Exact moving rigid moments and lifting accuracy]
\label{lem:moving-lift}\label{lem:lift}
Suppose $c,\theta\in W^{2,\infty}(0,T)$ and the swept body has
positive clearance from $\partial\Omega$. For
$\bar\eps+\sqrt2h<r_g$, the field $g_h(t)$ equals $b(t)$ on
every $B(s)$ and on every regularization support centered on $\Gamma(s)$,
for all $s,t\in[0,T]$, with width at most $\bar\eps$.
In particular this reproduction holds when the interface and lifting
are evaluated at different times. If the regularizing kernel has unit
mass and zero first moment, then
\begin{equation}\label{eq:moving-lift-exact-moments}
 J_{\eps,t}g_h(t)(X)=b(t,X),
 \qquad X\in\Gamma(t),\quad 0<\eps\le\bar\eps.
\end{equation}
Consequently $g_h(t)+Z_{h,\mathcal A,\eps,\mathcal P}(t)$
satisfies the prescribed regularized moments for every adaptive
configuration and every panel partition. Moreover,
\begin{equation}\label{eq:lift-rate}
 \begin{aligned}
 \norm{g_h-g}_{L^\infty(0,T;H^1)}&\le C h^2,\\
 \norm{g_h-g}_{L^\infty(0,T;L^2)}&\le C h^3,\\
 \norm{\partial_t(g_h-g)}_{L^\infty(0,T;L^2)}&\le C h^3.
 \end{aligned}
\end{equation}
The constants depend on the fixed cutoff and the prescribed
trajectory, but not on the regularization, surface partition, or
enrichment pattern.
\end{lemma}
\begin{proof}
The swept closed body is compact and lies a positive distance from
the outer boundary. A smooth cutoff with the stated plateau follows
by mollifying the indicator of a slightly larger neighborhood;
the mollification radius is chosen smaller than the gaps between
the nested neighborhoods and the outer wall. Thus the cutoff is
fixed throughout the run.

On the plateau, $\Psi_g=p_b$, and direct differentiation gives
$\curl p_b=b$. Each Cartesian cell intersecting a regularization
support lies within distance $\bar\eps+\sqrt2h$ of the swept body.
The streamfunction therefore equals the quadratic polynomial $p_b$
throughout that cell. Bicubic Hermite interpolation reproduces this
polynomial exactly. The same argument applies to every cell meeting
$B(s)$ for any $s$. Since the plateau contains the whole swept set,
this reasoning is independent of the time $t$ in the polynomial
coefficients. It proves the asserted cross-time reproduction by $g_h$.
The averaging of an affine field by a kernel of unit mass and zero
first moment equals that field at the kernel center, proving
\eqref{eq:moving-lift-exact-moments}. An even kernel has the required
zero first moment.

The cutoff is $C^5$ and fixed, while the polynomial coefficients
of $p_b$ belong to $W^{1,\infty}(0,T)$. Hence
$\Psi_g\in W^{1,\infty}(0,T;H^4(\Omega)\cap H^2_0(\Omega))$.
Apply \eqref{eq:moving-hermite-estimates} with $j=2$ and $j=1$,
and apply its $j=1$ version to $\partial_t\Psi_g$. The fixed
interpolant commutes with this weak derivative, giving
\eqref{eq:lift-rate}.
\end{proof}

The flow generated by $g$ also supplies a smooth identification of
the moving phases when a change of coordinates is useful in a proof.
It is the identity near the outer wall and is volume preserving
because $\divg g=0$. On each body trajectory it agrees with the
prescribed rigid velocity. Uniqueness for the flow ordinary
differential equation therefore maps $B(0)$ to $B(t)$ and
$\Gamma(0)$ to $\Gamma(t)$; the exterior is mapped accordingly.
This auxiliary flow justifies the trace chain rule used above.
The numerical transfer itself remains a projection on the fixed
physical Cartesian background and does not apply this flow or a
Piola transform.

If the physical velocity is extended inside the body by $b$, then
$w=u-g$ is zero in $B(t)$ as well as on $\Gamma(t)$. The approximation
results also allow a homogeneous interior field, provided the
background-domain forcing and initial data are specified consistently.
For the unsteady Stokes operator, the rigid extension has
$\Delta b=0$ and interior forcing $b_t$; the nonlinear convective
acceleration would be additional in a Navier--Stokes formulation.

\section{Affine time stepping, stability, and physical slip}\label{sec:energy}
Let $0=t_0<\cdots<t_N=T$, $\tau_n=t_n-t_{n-1}$, and $\tau_{\max}=\max_n\tau_n$. At each node choose any admissible enrichment set $\mathcal A^n$, regularization width $\eps_n$ and panel partition $\mathcal P^n$ on $\Gamma(t_n)$. In the Cartesian spaces constructed above, put
\begin{equation}\label{eq:Zn}
 Z^n=\{v_h\in X_{h,\mathcal A^n}:\Pi_{\mathcal P^n}J_{\eps_n,t_n}v_h=0\},
 \qquad P^n:L^2(\Omega)^2\longrightarrow Z^n.
\end{equation}
Here $P^n$ is the exact bulk orthogonal projection. Let $g_h^n=g_h(t_n)$ be the common coarse lift from Lemma~\ref{lem:lift}. Feasibility gives the affine velocity space $g_h^n+Z^n$, and its orthogonal projector is
\[
 \mathcal P_g^nv=g_h^n+P^n(v-g_h^n).
\]
With $u_h^0=\mathcal P_g^0u_0$, the scheme is
\begin{equation}\label{eq:scheme}
 u_h^n\in g_h^n+Z^n,\qquad
 \left(\frac{u_h^n-\mathcal P_g^nu_h^{n-1}}{\tau_n},v_h\right)
       +a(u_h^n,v_h)=\dual{f^n}{v_h}\quad(v_h\in Z^n).
\end{equation}
The preferred exact-integral load is $f^n=\tau_n^{-1}\int_{t_{n-1}}^{t_n}f(t)\,dt$. Other choices are allowed in the error theorem through an explicit load-consistency term. All time derivatives and transfers refer to the same physical background domain. No material advection or Piola mapping is built into \eqref{eq:scheme}.

Set $y_h^n=u_h^n-g_h^n$. Orthogonality against $Z^n$ gives the equivalent centered scheme
\begin{align}
 y_h^n&\in Z^n,\qquad
 \left(\frac{y_h^n-P^ny_h^{n-1}}{\tau_n},v_h\right)
       +a(y_h^n,v_h)=\dual{F_h^n}{v_h},\label{eq:centered-scheme}\\
 \dual{F_h^n}v&=\dual{f^n}v-
       \left(\frac{g_h^n-g_h^{n-1}}{\tau_n},v\right)-a(g_h^n,v).
       \label{eq:load}
\end{align}
The lifting term is its finite difference, not an endpoint replacement by $\partial_tg_h(t_n)$. Even when these differ by a small consistency term, they are not algebraically interchangeable. The diffusion term is likewise evaluated at $g_h^n$. This is the time-dependent version of the standard boundary-lifting reduction \citep[Chapter 33]{ern2021ii}; its exact simultaneous feasibility for all regularized constraints was proved in Lemma~\ref{lem:lift}.

\begin{theorem}[Unconditional centered energy stability]\label{thm:energy}
At every step \eqref{eq:scheme} has a unique velocity. Its centered form satisfies
\begin{equation}\label{eq:centered-energy}
 \frac12\bigl(\norm{y_h^n}_0^2-\norm{y_h^{n-1}}_0^2
       +\norm{y_h^n-y_h^{n-1}}_0^2\bigr)
       +\tau_n a(y_h^n,y_h^n)=\tau_n\dual{F_h^n}{y_h^n}.
\end{equation}
Moreover,
\begin{equation}\label{eq:jump-decomp}
 \norm{y_h^n-y_h^{n-1}}_0^2
 =\norm{y_h^n-P^ny_h^{n-1}}_0^2
       +\norm{(I-P^n)y_h^{n-1}}_0^2,
\end{equation}
and
\begin{equation}\label{eq:energy-bound}
 \max_n\norm{y_h^n}_0^2+\sum_n\norm{y_h^n-y_h^{n-1}}_0^2
          +\nu\sum_n\tau_n\norm{y_h^n}_U^2
 \le C\left(\norm{y_h^0}_0^2+
             \nu^{-1}\sum_n\tau_n\norm{F_h^n}_{U'}^2\right).
\end{equation}
These statements require neither nested spaces nor a bound on the number of mesh or geometry updates. They impose no relation between $\tau_n$ and $h$.
\end{theorem}
\begin{proof}
The matrix of $(v_h,z_h)/\tau_n+a(v_h,z_h)$ on $Z^n$ is positive definite. Thus the centered velocity exists uniquely, regardless of linear dependence among multiplier rows. Test \eqref{eq:centered-scheme} with $y_h^n$, use $(P^ny_h^{n-1},y_h^n)=(y_h^{n-1},y_h^n)$, and polarize. This gives \eqref{eq:centered-energy}. The two vectors in \eqref{eq:jump-decomp} are orthogonal. Summing and applying Young's inequality proves \eqref{eq:energy-bound}. These energy and projection principles are established tools in changing-space Stokes and DLM--IB analysis \citep{brenner2014,boffi2015,lundquist2021}; the present affine constraints and moving lift specify their application here.
\end{proof}

The load in \eqref{eq:load} is uniformly controlled. In particular,
\[
 \sum_n\tau_n\norm{\delta_ng_h}_0^2
 \le\norm{\partial_tg_h}_{L^2(0,T;L^2)}^2,
 \qquad \delta_ng_h=(g_h^n-g_h^{n-1})/\tau_n.
\]
The lift estimates and the bound on $g_h$ in $L^\infty(0,T;U)$ therefore control the energy by the prescribed motion and fluid data, independently of refinement history. This is driven stability, not decay of the total velocity in a moving-boundary problem.

\begin{corollary}[Physical slip on the moving curve]\label{cor:physical-slip}
Let $U_h(t)=u_h^n$ for $t\in(t_{n-1},t_n]$. With the exact swept-region lift,
\begin{align}
 &\left(\sum_n\tau_n
       \norm{\gamma_{t_n}u_h^n-b(t_n)}_{L^2(\Gamma(t_n))}^2\right)^{1/2}
 \le C(\sqrt{\bar\eps}+\sqrt{\bar\ell})
             \left(\sum_n\tau_n\norm{y_h^n}_U^2\right)^{1/2},
             \label{eq:nodal-slip}\\
 &\norm{\gamma_tU_h-b(t)}_{L^2(0,T;L^2(\Gamma(t)))}
 \le C(\sqrt{\bar\eps}+\sqrt{\bar\ell}+\sqrt{\tau_{\max}})
              \left(\sum_n\tau_n\norm{y_h^n}_U^2\right)^{1/2}
       +C\tau_{\max}.\label{eq:physical-slip}
\end{align}
The last constant depends on $\partial_tb$ on the swept region.
\end{corollary}
\begin{proof}
At a node, $g_h^n=b(t_n)$ on $\Gamma(t_n)$ and $y_h^n$ satisfies homogeneous moments, so Lemma~\ref{lem:trace} applies. At any $t$ in the same interval, Lemma~\ref{lem:moving-trace} controls the trace of $y_h^n$ on $\Gamma(t)$. The lift constructed on the entire swept region also satisfies $g_h^n=b(t_n,x)$ on $\Gamma(t)$, not only on its nodal curve. Finally $\norm{b(t_n)-b(t)}_{L^2(\Gamma(t))}\le C\tau_n$. Integrate these bounds in time.
\end{proof}

For completeness, the uncentered kinetic identity is
\begin{equation}\label{eq:physical-energy}
 \frac12\bigl(\norm{u_h^n}_0^2-\norm{u_h^{n-1}}_0^2
        +\norm{u_h^n-u_h^{n-1}}_0^2\bigr)
 +\tau_n a(u_h^n,u_h^n)=\tau_n\dual{f^n}{u_h^n}+\tau_n\mathcal W_h^n,
\end{equation}
where
\[
 \mathcal W_h^n=(\delta_nu_h,g_h^n)+a(u_h^n,g_h^n)-\dual{f^n}{g_h^n}.
\]
To verify it, test \eqref{eq:scheme} with $u_h^n-g_h^n$, replace the projected difference by the unprojected one in that pairing, and polarize. The work term need not vanish. This is a background-domain balance including the artificial interior. An exterior hydrodynamic force or torque requires the corresponding interior correction; \eqref{eq:physical-energy} is not a two-way rigid-body energy theorem.

\section{Convergence for a moving prescribed rigid body}
\label{sec:convergence}

The estimate in this section is conditional on explicitly stated
regularity of the exact solution. It does not assert that arbitrary
finite-energy data have that regularity. All transfer operators act in
the original Eulerian bulk inner product. No transported mesh or
material time derivative is introduced in the numerical scheme.

\subsection{Regularity and the comparison trajectory}
Use the piecewise norm $\mathcal M_t$ defined in Section~\ref{sec:moving-approximation}.
Let $u$ satisfy the Eulerian weak equation and reaction identity
\eqref{eq:traction}, and set $w=u-g$. We assume that
\begin{align}
 &w\in H^1(0,T;L^2(\Omega)^2),\qquad
       w(t)\in V(t),\nonumber\\
 &M_0:=\sup_{0\le t\le T}\mathcal M_t(w(t))<\infty,
 \qquad
 M_1:=\left(\int_0^T\mathcal M_t(\partial_t w(t))^2\,dt\right)^{1/2}
       <\infty.\label{eq:strong-regularity}
\end{align}
The side restrictions and their derivatives are interpreted in the
Sobolev sense on the smooth moving space--time phases. The trace
differentiation justified in Lemma~\ref{lem:moving-recovery} uses these
explicit assumptions. In particular,
$\partial_t w$ in \eqref{eq:strong-regularity} is the \emph{Eulerian}
derivative. Bounds for a material derivative alone do not imply the
displayed spatial regularity. The Eulerian derivative may jump across
$\Gamma(t)$ and need not belong to $H^1(\Omega)^2$ or $V(t)$.
The trace compatibility is $w|_{\Gamma(t)}=0$, not
$\partial_t w|_{\Gamma(t)}=0$.

For the reaction in \eqref{eq:traction}, assume
\begin{equation}\label{eq:reaction-norm}
 \Lambda:=\left(\int_0^T
              \norm{\lambda(t)}_{L^2(\Gamma(t))}^2\,dt\right)^{1/2}
             <\infty.
\end{equation}
Surface norms are defined by the rigid parametrization of $\Gamma(t)$,
which preserves arclength. Define also
\[
 \mathfrak G=\norm g_{W^{1,\infty}(0,T;H^3(\Omega)^2)}.
\]
This quantity is finite for the smooth fixed-cutoff lifting constructed
in Lemma~\ref{lem:moving-lift} under the stated motion assumptions.
The constants below may depend on the fixed body, its clearance from
the outer boundary, the prescribed motion, the fixed cutoff, $T$, and
$\nu$. They are independent of the choices and number of local
enrichments, surface partitions, and regularization widths.

Write $\bar\eps=\max_n\eps_n$, $\bar\ell=\max_n\ell_n$, and
$\tau_{\max}=\max_n\tau_n$. Lemma~\ref{lem:moving-recovery} constructs,
on the retained coarse Cartesian grid, a trajectory
\begin{equation}\label{eq:comparison-trajectory}
 z_h(t)=Q_h(t)w(t),\qquad \eta(t)=w(t)-z_h(t),
 \qquad z_h(t_n)\in Z^n.
\end{equation}
With $r_h=\sqrt{h+\bar\eps}$, its estimates imply
\begin{align}
 \sup_t\norm{\eta(t)}_U&\le C r_hM_0,\nonumber\\
 \norm{\partial_t\eta}_{L^2(0,T;L^2(\Omega))}
   &\le C r_h(M_0+M_1).
 \label{eq:comparison-estimates}
\end{align}
These are the two different norms needed by the energy argument. An
$H^1$-small Eulerian derivative of the comparison error is neither
asserted nor used. Lemma~\ref{lem:moving-time-modulus} also gives
\begin{equation}\label{eq:time-modulus-used}
 \norm{w(t)-w(s)}_U
 \le C\sqrt{|t-s|}\,M_0
       +C\int_{\min(s,t)}^{\max(s,t)}
                 \mathcal M_r(\partial_r w(r))\,dr.
\end{equation}

\subsection{Consistency on the current constraint space}
For any time-dependent quantity $q$, let
$\bar q^n=\tau_n^{-1}\int_{t_{n-1}}^{t_n}q(s)\,ds$.
The selected load $f^n$ need not equal $\bar f^n$ exactly; measure its
error by
\begin{equation}\label{eq:load-error}
 E_f=\left(\sum_n\tau_n
                   \norm{f^n-\bar f^n}_{U'}^2\right)^{1/2}.
\end{equation}
The primary theoretical choice $f^n=\bar f^n$ gives $E_f=0$.
For the centered exact and discrete loads, write
\begin{align}
 \dual{\mathcal F(t)}v
    &=\dual{f(t)}v-\ip{\partial_tg(t)}v-a(g(t),v),\nonumber\\
 \dual{\mathcal F_h^n}v
    &=\dual{f^n}v-\ip{\delta g_h^n}v-a(g_h(t_n),v),
 \qquad
 \delta g_h^n=\frac{g_h(t_n)-g_h(t_{n-1})}{\tau_n}.
 \label{eq:loads-comparison}
\end{align}
The centered reaction identity is consequently
\begin{equation}\label{eq:centered-reaction}
 \ip{\partial_t w(t)}v+a(w(t),v)
       +\int_{\Gamma(t)}\lambda(t)\cdot\gamma_t v\,ds
       =\dual{\mathcal F(t)}v,
 \qquad v\in U,
\end{equation}
for almost every $t$.

\begin{lemma}[Load and moving-interface residuals]
\label{lem:consistency}
Under the preceding assumptions,
\begin{equation}\label{eq:lift-load-defect}
 \left(\sum_n\tau_n
   \norm{\mathcal F_h^n-\overline{\mathcal F}^{\,n}}_{U'}^2\right)^{1/2}
       \le E_f+C(h^2+\tau_{\max})\mathfrak G.
\end{equation}
For $v_h\in Z^n$, define
\[
 L_n(v_h)=\frac1{\tau_n}\int_{t_{n-1}}^{t_n}
             \int_{\Gamma(s)}\lambda(s)\cdot\gamma_s v_h\,ds_\Gamma\,ds.
\]
Then
\begin{align}
 |L_n(v_h)|&\le C\bigl(\sqrt{\eps_n}+\sqrt{\ell_n}
                                  +\sqrt{\tau_n}\bigr)
       \overline{\norm\lambda}_{\Gamma}^{\,n}\norm{v_h}_U,
       \label{eq:reaction-residual}\\
 \overline{\norm\lambda}_{\Gamma}^{\,n}
       &:=\frac1{\tau_n}\int_{t_{n-1}}^{t_n}
                        \norm{\lambda(s)}_{L^2(\Gamma(s))}\,ds.
       \nonumber
\end{align}
Finally,
\begin{equation}\label{eq:viscous-time-defect}
 \left(\sum_n\tau_n
             \norm{w(t_n)-\bar w^n}_U^2\right)^{1/2}
       \le C\sqrt{\tau_{\max}}(M_0+M_1).
\end{equation}
\end{lemma}
\begin{proof}
Let $d_h=g_h-g$. Subtraction of the two loads gives the exact identity
\[
 \dual{\mathcal F_h^n-\overline{\mathcal F}^{\,n}}v
  =\dual{f^n-\bar f^n}v-\ip{\overline{\partial_td_h}^{\,n}}v
       -a(d_h(t_n),v)-a(g(t_n)-\bar g^n,v).
\]
The fixed-cutoff Hermite lifting estimate gives
\[
 \norm{\partial_td_h}_{L^2(0,T;L^2)}
     +\sup_t\norm{d_h(t)}_U\le Ch^2\mathfrak G.
\]
Here the supremum follows also from the one-dimensional
$H^1$-in-time embedding for the finite family of lifting coefficients.
Jensen's inequality controls the averaged derivative. The fundamental
theorem of calculus and Cauchy--Schwarz give
\[
 \sum_n\tau_n\norm{g(t_n)-\bar g^n}_U^2
       \le\tau_{\max}^2\norm{\partial_tg}_{L^2(0,T;U)}^2.
\]
Poincare's inequality and the triangle inequality in the weighted
sequence norm prove \eqref{eq:lift-load-defect}.

Let $R_{s,n}$ denote the exact rigid map from $\Gamma(t_n)$ to
$\Gamma(s)$. It preserves surface measure. By the moving-trace estimate
of Lemma~\ref{lem:moving-trace} and the current-space trace defect,
\begin{align*}
 \norm{\gamma_s v_h}_{L^2(\Gamma(s))}
 &\le \norm{\gamma_s v_h\circ R_{s,n}-\gamma_{t_n}v_h}
                                  _{L^2(\Gamma(t_n))}
             +\norm{\gamma_{t_n}v_h}_{L^2(\Gamma(t_n))}\\
 &\le C\bigl(\sqrt{|s-t_n|}+\sqrt{\eps_n}
                      +\sqrt{\ell_n}\bigr)\norm{v_h}_U.
\end{align*}
Integration against $\lambda(s)$ proves
\eqref{eq:reaction-residual}. In particular, the time-averaged
reaction is not incorrectly evaluated on the current interface.
Jensen's inequality gives
$\sum_n\tau_n(\overline{\norm\lambda}_{\Gamma}^{\,n})^2\le\Lambda^2$.

Apply \eqref{eq:time-modulus-used} for $s\in(t_{n-1},t_n)$,
average in $s$, and then use Cauchy--Schwarz. This bounds
$\norm{w(t_n)-\bar w^n}_U$ by
$C\sqrt{\tau_n}(M_0+
\norm{\mathcal M_{\cdot}(\partial_tw)}_{L^2(t_{n-1},t_n)})$.
Summation proves \eqref{eq:viscous-time-defect}, with constants allowed
to depend on $T$.
\end{proof}

\subsection{The energy error estimate}
Define the explicit residual size
\begin{equation}\label{eq:residual-size}
 \begin{split}
 \mathfrak R_h={}&\sqrt{h+\bar\eps}\,(M_0+M_1)
          +\sqrt{\tau_{\max}}(M_0+M_1)\\
       &+(\sqrt{\bar\eps}+\sqrt{\bar\ell}
                       +\sqrt{\tau_{\max}})\Lambda
          +(h^2+\tau_{\max})\mathfrak G+E_f.
 \end{split}
\end{equation}
\begin{theorem}[Moving-geometry velocity convergence]
\label{thm:convergence}
Assume the collision-free rigid motion and Cartesian spaces specified
above, sufficiently small $h+\bar\eps$ for the collar construction,
and \eqref{eq:strong-regularity}--\eqref{eq:reaction-norm}.
Use the true affine initialization
\[
 u_h^0=g_h(0)+P^0\bigl(u(0)-g_h(0)\bigr)
\]
and the scheme \eqref{eq:scheme}, equivalently
\eqref{eq:centered-scheme}. Then
\begin{equation}\label{eq:moving-energy-error}
 \max_{0\le n\le N}\norm{u_h^n-u(t_n)}_0
 +\left(\sum_{n=1}^N\tau_n
                  \norm{u_h^n-u(t_n)}_U^2\right)^{1/2}
       \le C\mathfrak R_h.
\end{equation}
The constant is independent of the number and choices of mesh changes.
There is no restriction coupling $\tau_n$ to $h$, $\eps_n$, or a
remeshing frequency.

For the piecewise constant reconstruction $U_h(t)=u_h^n$ on
$(t_{n-1},t_n]$, set $U_h(0)=u_h^0$. The same right-hand side, with a
different constant, bounds
\begin{equation}\label{eq:moving-reconstruction-error}
 \sup_{0\le t\le T}\norm{U_h(t)-u(t)}_0
                      +\norm{U_h-u}_{L^2(0,T;U)}.
\end{equation}
Consequently, for a fixed exact solution in this class, simultaneous
$h,\bar\eps,\bar\ell,\tau_{\max},E_f\to0$ gives strong convergence in
both norms. In particular the rate for exact time-averaged loads is
$C_{\rm data}(\sqrt h+\sqrt{\bar\eps}
                       +\sqrt{\bar\ell}+\sqrt{\tau_{\max}})$.
\end{theorem}
\begin{proof}
Put $z^n=z_h(t_n)$ and $e^n=y_h^n-z^n$, where
$y_h^n=u_h^n-g_h(t_n)\in Z^n$. The previous comparison $z^{n-1}$
need not belong to the current space. Nevertheless, orthogonality
gives
\begin{equation}\label{eq:comparison-pairing}
 \ip{P^nz^{n-1}}{v_h}=\ip{z^{n-1}}{v_h}
                      \qquad(v_h\in Z^n).
\end{equation}
Thus subtraction of the comparison produces its ordinary Eulerian
time difference, with no additional projection-change term.
Average \eqref{eq:centered-reaction} in time and subtract it from the
discrete centered equation. Since
$\delta w^n=\overline{\partial_tw}^{\,n}$ and
$\delta z^n=\delta w^n-\delta\eta^n$, the result is
\begin{align}
 \ip{(e^n-P^ne^{n-1})/\tau_n}{v_h}+a(e^n,v_h)
     &=\mathcal R_n(v_h),\label{eq:error-equation}\\
 \mathcal R_n(v_h)
     &=\dual{\mathcal F_h^n-\overline{\mathcal F}^{\,n}}{v_h}
       +L_n(v_h)+\ip{\delta\eta^n}{v_h}\nonumber\\
     &\quad +a(\eta(t_n),v_h)
       -a(w(t_n)-\bar w^n,v_h).
       \nonumber
\end{align}
This is the usual residual-energy argument for backward Euler; compare
the dynamic-space argument in \citet[Section 3.1]{brenner2014}.
The moving comparison estimates and the moving-interface reaction
bound above are the specific ingredients that close it here.

Let
$r_n=\sup_{0\ne v_h\in Z^n}|\mathcal R_n(v_h)|/\norm{v_h}_U$,
with $r_n=0$ if $Z^n=\{0\}$. From
\eqref{eq:comparison-estimates}, Jensen's inequality, and
Lemma~\ref{lem:consistency},
\begin{equation}\label{eq:residual-sequence-bound}
 \left(\sum_n\tau_nr_n^2\right)^{1/2}\le C\mathfrak R_h.
\end{equation}
In particular,
$\sum_n\tau_n\norm{\delta\eta^n}_0^2
\le\norm{\partial_t\eta}_{L^2(0,T;L^2)}^2$;
no global $H^1$ regularity of $\partial_tw$ is used.

Test \eqref{eq:error-equation} with $e^n$ and multiply by $2\tau_n$.
By \eqref{eq:comparison-pairing} and polarization,
\[
 \norm{e^n}_0^2-\norm{e^{n-1}}_0^2
 +\norm{e^n-e^{n-1}}_0^2+2\nu\tau_n\norm{e^n}_U^2
       =2\tau_n\mathcal R_n(e^n).
\]
Young's inequality and summation therefore give, for every $k$,
\begin{equation}\label{eq:error-energy}
 \norm{e^k}_0^2+\sum_{n=1}^k\norm{e^n-e^{n-1}}_0^2
       +\nu\sum_{n=1}^k\tau_n\norm{e^n}_U^2
 \le\norm{e^0}_0^2+\nu^{-1}\sum_{n=1}^k\tau_nr_n^2.
\end{equation}
The affine initialization and $P^0z^0=z^0$ give
$e^0=P^0(\eta(0)+g(0)-g_h(0))$. Contractivity bounds its norm
by $Cr_hM_0+Ch^2\mathfrak G$.
Combining \eqref{eq:error-energy} with
\eqref{eq:residual-sequence-bound} proves the desired bounds for $e$.
Finally,
\[
 u_h^n-u(t_n)=e^n-\eta(t_n)+g_h(t_n)-g(t_n).
\]
The spatial recovery and lifting estimates prove
\eqref{eq:moving-energy-error}.

For the reconstructed energy norm, use
\eqref{eq:time-modulus-used} interval by interval and
$g\in H^1(0,T;U)$; the extra error is bounded by
$C\sqrt{\tau_{\max}}(M_0+M_1)
 +C\tau_{\max}\mathfrak G$.
For the reconstructed supremum bulk norm, apply the fundamental
theorem of calculus separately to $w$ and the smooth prescribed lift:
\[
 \sup_n\sup_{t\in[t_{n-1},t_n]}
       \norm{w(t_n)-w(t)}_0
       \le\sqrt{\tau_{\max}}
                  \norm{\partial_tw}_{L^2(0,T;L^2)},
\]
while the corresponding lift difference is at most
$\tau_{\max}\norm{\partial_tg}_{L^\infty(0,T;L^2)}$.
The first derivative norm is bounded by $CM_1$. These two terms are
already included in \eqref{eq:residual-size}, proving
\eqref{eq:moving-reconstruction-error}.
\end{proof}

\begin{corollary}[Vanishing centered transfer losses]
\label{cor:vanishing-loss}
Under the convergent parameter sequence in
Theorem~\ref{thm:convergence},
\[
 \sum_n\norm{y_h^n-y_h^{n-1}}_0^2\longrightarrow0.
\]
Hence both the accumulated centered projection loss and the
accumulated centered time-step loss in the orthogonal decomposition
of the energy identity tend to zero.
\end{corollary}
\begin{proof}
Equation~\eqref{eq:error-energy} implies
$\sum_n\norm{e^n-e^{n-1}}_0^2\to0$.
Moreover, $z_h=w-\eta\in H^1(0,T;L^2)$ and
\eqref{eq:comparison-estimates} bounds its derivative uniformly.
Thus
\[
 \sum_n\norm{z_h(t_n)-z_h(t_{n-1})}_0^2
       \le\tau_{\max}\norm{\partial_tz_h}_{L^2(0,T;L^2)}^2
       \longrightarrow0.
\]
The triangle inequality squared proves the assertion for $y_h=e+z_h$.
The two nonnegative orthogonal losses sum to that full increment loss.
\end{proof}

\begin{remark}[Endpoint forcing and the time rate]
\label{rem:endpoint-load}
The load term \eqref{eq:load-error} permits the independently evaluated
endpoint forcing used in a manufactured-solution test. For example,
suppose the bulk force has uniformly bounded values on each side of
the moving interface, and its sidewise Eulerian time derivative has
an $L^2$-in-time $L^\infty$ bound. Splitting into the region swept by
the interface between $s$ and $t$, of area at most $C|t-s|$, and its
complement gives
\[
 \norm{f(t)-f(s)}_{L^2(\Omega)}
       \le C\sqrt{|t-s|}\,M_{f,0}
             +C\int_{\min(s,t)}^{\max(s,t)}m_{f,1}(r)\,dr.
\]
The same averaging argument as in
\eqref{eq:viscous-time-defect}, followed by Poincare's inequality,
gives $E_f\le C\sqrt{\tau_{\max}}
(M_{f,0}+\norm{m_{f,1}}_{L^2(0,T)})$ for $f^n=f(t_n)$.
This additional regularity is required only for that choice of load.
The half-order time bound in the theorem allows a gradient jump to
move with the interface. A first-order energy estimate is not inferred
from the formal order of backward Euler.
\end{remark}

\section{Manufactured moving-ellipse verification}\label{sec:numerics}
\newcommand{\NumQuadDifference}{1.15\times10^{-5}}
\newcommand{\NumTimeDifference}{1.60\times10^{-4}}
\newcommand{\NumEnergyResidual}{2.48\times10^{-15}}
\newcommand{\NumFullEnergyResidual}{7.99\times10^{-15}}
\newcommand{\NumConstraintResidual}{3.17\times10^{-16}}

We use a continuous manufactured solution to check the implementation,
following the verification principle of \citet{salari2000}. The body both
translates and changes its orientation; it is not a disk whose rotation
leaves the geometric interface fixed. The calculations test the stated
Eulerian method and its identities. They do not establish an asymptotic
rate, adaptive optimality, or a quadrature-consistency theorem.

\subsection{Exact geometry, velocity, forcing, and reaction}
Let $T=0.5$, $\nu=0.1$, and let the reference body be an ellipse with
semiaxes $a_1=0.19$ and $a_2=0.115$. Prescribe
\begin{equation}\label{eq:numerical-motion}
 c(t)=\bigl(0.5+0.04\sin(2t),\ 0.5+0.03\sin(3t)\bigr),
 \qquad \theta(t)=0.6\sin(2t).
\end{equation}
For $q=Q(\theta(t))^T(x-c(t))$, put
\begin{equation}\label{eq:numerical-levelset}
 \phi(t,x)=q_1^2/a_1^2+q_2^2/a_2^2-1,\qquad
 W(x)=x_1^2(1-x_1)^2x_2^2(1-x_2)^2,\qquad
 \alpha(t)=0.3+0.2\sin(2t).
\end{equation}
Use the fixed-origin lift of \eqref{eq:general-rigid-lift}, with a radial
cutoff about $x_*=(1/2,1/2)$ equal to one for $r\le0.40$ and zero for
$r\ge0.49$. In the transition, the implemented $C^5$ cutoff is
\[
 \chi_*(r)=1-2772\int_0^{s(r)}z^5(1-z)^5\,dz,
 \qquad s(r)=\frac{r^2-0.40^2}{0.49^2-0.40^2}.
\]
This has the finite derivative bounds needed by the interpolation
estimates. Define the exact solution by
\begin{equation}\label{eq:numerical-exact}
 \psi_w(t,x)=\alpha(t)W(x)\max\{\phi(t,x),0\}^2,\qquad
 w=\curl\psi_w,\qquad u=g+w,\qquad p=0.
\end{equation}
The field is divergence free, is zero on the outer wall, and equals the
prescribed rigid velocity in the body. Its exterior interface shear is
nonzero: the residual velocity vanishes to first order in the normal
distance, rather than on an open collar. All spatial derivatives and the
Eulerian time derivative are evaluated analytically from these formulas.
The bulk forcing is $f=\partial_tu-\nu\Delta u$ separately in $F(t)$ and
$B(t)$. In particular, its interior value is exactly
\eqref{eq:interior-force}. The initial condition is the nonzero exact
field at $t=0$; its discrete value is the constrained affine $L^2$
projection.

For an independent reaction check, let $n_B=\nabla\phi/|\nabla\phi|$
point from the body into the fluid. The sign convention in
\eqref{eq:traction} gives
\begin{equation}\label{eq:numerical-reaction}
 \lambda=-2\nu\alpha(t)W|\nabla\phi|^2J n_B\quad\hbox{on }\Gamma(t).
\end{equation}
The bulk weak residual is therefore $-\int_\Gamma\lambda\cdot v$.
Four smooth solenoidal test velocities with zero outer trace verify this
identity with relative discrepancy $2.08\times10^{-8}$ and maximum
absolute discrepancy $8.48\times10^{-12}$. This check uses continuous
fields and surface integrals, not the discrete system matrices.

\begin{figure}[tb]
 \centering\includegraphics[width=\textwidth]{numerics/figures/moving_geometry.pdf}
 \caption{Left: the translating and rotating ellipse at three times,
 with a representative enriched Cartesian patch at $t=T$ for $M=24$.
 Right: speed of the continuous exact velocity. The narrow outer cutoff
 transition contributes appreciably to the coarse-grid approximation error.}
 \label{fig:moving-geometry}
\end{figure}

\subsection{Discrete realization and diagnostics}
The coarse grid has $h=1/M$. Each enriched coarse cell is bisected in
both coordinates and contributes the four Hermite degrees of freedom at
its center; the complete coarse space remains present. Dynamic runs
alternate one-sided patches near the moving ellipse. Specifically, cell
centers satisfy $|\phi|<1.7h\max\{|\nabla\phi|,1\}$ and either
$x_1<c_1(t)+h/4$ or $x_1>c_1(t)-h/4$. A frozen-enrichment control
retains its initial Cartesian patch throughout the run, while its
interface constraints still move.

We take $\eps=0.5h$ and partition the ellipse into
$P=\lceil |\Gamma|/h\rceil$ equal angular intervals. Their arclengths
are nonuniform, with $\ell\le2\pi a_1/P$. A product of compact smooth
one-dimensional bump kernels is supported in a square of half-width
$\eps/\sqrt2$, hence inside the prescribed radius-$\eps$ ball. Kernel
integration is split at Cartesian half-cell boundaries and their
reflections about each kernel center. Positive weights are normalized
on each axis and preserve zero first moment. This preserves the rigid
moments even though the remaining integrals are approximate.

The fixed lift is reproduced on the whole support region, not merely
at panel averages. Indeed, for every time in $[0,T]$, every coarse cell
meeting any kernel support lies within radius
\[
 0.05+0.19+\eps+\sqrt2h
 \le0.399518<0.40\qquad(M\ge12).
\]
Thus the streamfunction is quadratic throughout each such cell. A
separate check at 46,656 support points over 81 time nodes for each of
$M=12,24,48$ gives a maximum rigid-velocity interpolation error
$2.34\times10^{-15}$.

Bulk mass and stiffness matrices use polynomial-exact four-point Gauss
rules in each coordinate of the Cartesian half-cells. Loads and exact
error integrals use six-point rules on uncut half-cells and ten-point
nested rules on cells split at the exact ellipse and cutoff-circle
intersections. The default kernel and angular panel rules have orders
six and four. Sharp traces use ten-point rules on exact ellipse arcs
split at Cartesian crossings. A stronger-quadrature run increases these
orders to $(10,16)$ for bulk/cut integration, $(10,8)$ for kernel/panel
integration, and $16$ for the sharp trace.

The implemented load is $f(t_n)$, rather than its exact interval average.
The centered right-hand side retains the exact difference
$-(g_h(t_n)-g_h(t_{n-1}))/\tau_n$ and the endpoint viscous lift. Thus it
is algebraically equivalent to the true affine scheme. A separate dense
solve of the untransformed affine saddle system agrees to relative
coefficient error $2.82\times10^{-15}$. Endpoint load quadrature is an
additional load-consistency term in the theorem. The manufactured force
is bounded and piecewise smooth across a moving smooth interface, so
its swept-strip time modulus yields a vanishing load defect; we do not
set that defect to zero.

Write $u_h^n=g_h(t_n)+y_h^n$. We record final relative errors
$E_0=\norm{u_h^N-u(T)}_0/\norm{u(T)}_0$ and
$E_1=\norm{u_h^N-u(T)}_U/\norm{u(T)}_U$, and the sharp-slip diagnostic
\[
 D_\Gamma=\left(\sum_n\tau_n
   \norm{\gamma_{t_n}u_h^n-b(t_n)}_{L^2(\Gamma(t_n))}^2\right)^{1/2}.
\]
This last quantity samples the moving interface at time nodes; it is
not the continuous-in-time norm on the full moving surface. The
reported projection loss is the centered quantity
$\sum_n\norm{y_h^{n-1}-P^ny_h^{n-1}}_0^2$, not the distance of the
physical old velocity to the new affine space.

\subsection{Results and scope of the checks}
Table~\ref{tab:moving-results} and Figure~\ref{fig:moving-convergence}
use $N=80$ equal steps and switch the patch side at every step.
The error components are $e_g=\norm{g_h(T)-g(T)}_0$ and
$e_y=\norm{y_h^N-w(T)}_0$. The total error decreases from $49.6038\%$
to $1.9965\%$ over this finite-resolution sequence. The large
coarsest-grid error is substantially associated with the narrow lift
cutoff: $e_g$ decreases from $0.264$ to $0.0104$, while $e_y$ decreases
from $0.102$ to $0.00223$. These are not independent orthogonal error
components, so their squares should not be added. At the finest grid,
the exact residual has norm $0.1506$ and omitting it entirely would give
$31.53\%$ relative error; the computation is not merely reproducing the
lift. The three resolutions do not identify an asymptotic rate or
quantify an advantage of adaptive marking.

\begin{table}[tb]
 \centering\small
 \caption{Moving-ellipse verification with $N=80$, $T=0.5$.
 $E_0,E_1$ are shown as percentages; the remaining columns are absolute norms.}
 \label{tab:moving-results}
 \begin{tabular}{rrrrrr}
\toprule
$M$ & $100E_0$ & $100E_1$ & $D_\Gamma$ & $e_g$ & $e_y$ \\
\midrule
12 & 49.6038 & 78.2956 & $1.31\times10^{-3}$ & $2.64\times10^{-1}$ & $1.02\times10^{-1}$ \\
24 & 12.6951 & 36.5950 & $4.22\times10^{-4}$ & $7.11\times10^{-2}$ & $2.42\times10^{-2}$ \\
48 & 1.9965 & 10.9414 & $1.87\times10^{-4}$ & $1.04\times10^{-2}$ & $2.23\times10^{-3}$ \\
\bottomrule
\end{tabular}

\end{table}
\begin{figure}[tb]
 \centering\includegraphics[width=\textwidth]{numerics/figures/moving_convergence.pdf}
 \caption{Left: total, lift, and centered velocity errors, all normalized
 by the exact total $L^2$ norm at $T$. Right: nodal sharp-slip diagnostic.
 The curves are observed errors, not claimed convergence-rate fits.}
 \label{fig:moving-convergence}
\end{figure}

The four additional runs hold $M=24$ fixed: frozen enrichment,
patch-side switching every eight steps, $N=160$, and stronger quadrature.
The first three $N=80$ mesh histories have respectively $0$, $24$, and
$80$ actual enrichment changes; all have $80$ geometric updates.
Their final relative errors agree within $1.8\times10^{-7}$ in absolute
value. Figure~\ref{fig:moving-controls} shows that the centered
projection loss can be positive even with frozen enrichment because
the constraints themselves move. Halving the time step changes the
reconstructed final velocity by relative bulk $L^2$ difference
$\NumTimeDifference$; the corresponding difference after increasing
quadrature is $\NumQuadDifference$. The spatial error dominates this
temporal comparison, which is not presented as a temporal-rate study.

\begin{figure}[tb]
 \centering\includegraphics[width=\textwidth]{numerics/figures/moving_controls.pdf}
 \caption{Centered projection loss and sharp slip for three refinement
 histories at $M=24$. The geometric interface moves in every run.
 Nearly overlapping slip curves indicate small sensitivity in this test,
 not a theorem about arbitrary approximate transfers.}
 \label{fig:moving-controls}
\end{figure}

Across all seven cases, the maximum absolute centered energy residual is
$\NumEnergyResidual$, the full-velocity work-identity residual is
$\NumFullEnergyResidual$, and the affine constraint residual is
$\NumConstraintResidual$. These algebraic checks use the same assembled
quadrature on both sides of each identity. They do not certify the
accuracy of that quadrature. Independent central differences of the
continuous velocity check its analytic gradient, Laplacian, and time
derivative to relative discrepancies $1.24\times10^{-9}$,
$3.91\times10^{-7}$, and $9.61\times10^{-11}$, respectively.
The archive contains all seven configurations, raw coefficient and
history arrays, the exact-field, traction, affine-step and lift checks,
and figure/table generators. No full PDE proof or numerical solver
correctness claim is inferred from the Lean companion.

\FloatBarrier
\section{Scope, limitations, and the route to coupled motion}\label{sec:discussion}
The result covers a general smooth prescribed translation and rotation of one planar rigid body, including noncircular shapes, as long as a positive wall separation persists. It permits geometry, regularization, surface panels, and fine-enrichment patches to change at every time node. No time-step restriction counts those changes. The interface and all integrals in the theorem are exact, and the spatial limit refines the retained coarse grid. Holding that coarse grid fixed while only changing local patches is not a convergence sequence covered by the theorem.

The mathematical assumptions are stronger than those of a general weak moving-domain Stokes problem. The quantitative conclusion assumes the stated piecewise spatial regularity, Eulerian time regularity and continuous reaction bound. We do not prove those norms are uniformly bounded for arbitrary data or near a collision. The contribution is a constructive approximation and error argument under those hypotheses, rather than a new general well-posedness theorem. In particular, the half-order time bound reflects a moving interface at which gradients may jump. It does not establish a sharp temporal rate.

A fixed cutoff on the swept region is legitimate for the \emph{lift}: a rigid velocity is affine in space and can be reproduced on every relevant kernel support. The same construction would not be legitimate for a \emph{zero-velocity comparison}: forcing it to vanish on the entire swept region would suppress actual fluid motion. The moving collar of Lemma~\ref{lem:collar} is needed precisely to avoid that loss of approximation. Its constants depend on the prescribed motion and interface geometry, but not on how a user chooses fine patches.

Physical slip between nodes is distinct from nodal constraint feasibility. Even a vanishing nodal moment residual does not directly control the trace on $\Gamma(t)$ for $t\ne t_n$. Lemma~\ref{lem:moving-trace} supplies that missing geometric term. Similarly, exact multiplier-row feasibility does not imply a uniform multiplier inf--sup constant or good finite-precision conditioning. Our proofs concern the uniquely determined constrained velocity and do not establish multiplier convergence.

The numerical realization evaluates convolution, surface constraints and cut-domain forces by quadrature. It therefore adds consistency terms absent from the theorem. The companion reports quadrature sensitivity and algebraic residuals rather than treating those computations as a proof for arbitrary marker kernels, approximate projections, mass lumping, geometry approximations or conventional MAC coarse--fine stencils. There is also no error-based marking theorem or adaptive optimality assertion. Several neighboring unfitted methods analyze geometric errors that are deliberately excluded here \citep{lehrenfeld2019,vonwahl2022}.

For fluid-driven motion, the trajectory is an unknown rather than data. The current constants depend on that trajectory, and the velocity theorem alone gives no control of its position or orientation error. A subsequent analysis would need coupled translational and angular momentum equations, consistent hydrodynamic work, correction for the fictitious interior, and a comparison argument for two different body configurations. A collision-free interval with positive mass and inertia is a natural starting point, but no two-way coupling theorem is claimed in this paper. Flexible bodies, multiple interacting bodies, nonlinear Navier--Stokes flow and free surfaces are likewise additional problems.

\section{Formal verification and reproducibility}\label{sec:formal}
The Lean companion was compiled with Lean~4.19.0 \citep{demoura2021} and a pinned Mathlib dependency \citep{mathlib2020}. It contains 35 checked theorems: the 26 unchanged algebraic results from Part~I and nine new statements in \texttt{MovingComparison.lean}. The new module formalizes current-space projection against a moving comparison, the equivalent physical affine weak equation, one-step and cumulative error estimates retaining the full error jump, and finite weighted Cauchy estimates. In particular, the previous comparison is not assumed to lie in the current subspace. The cumulative bound is derived from an explicit weak scheme and an explicit residual estimate, rather than asserted from the PDE theorem.

\begin{center}
\begin{tabularx}{\textwidth}{@{}p{.27\textwidth}X@{}}
\toprule
Component & Verified scope \\\midrule
Moving comparison & Actual orthogonal projection; ordinary comparison time difference; no nesting or previous-membership assumption.\\
Changing affine lift & Equivalence between the physical affine scheme and the centered error equation with reference $g_h^n+z_h^n$.\\
Error energy & Full squared error jumps and dissipation in one-step and summed estimates, conditional on the stated analytic residual bound.\\
Weighted sums & Finite weighted Cauchy and discrete trajectory-increment inequalities.\\
Inherited results & Linear/affine projection, step energy and discrete interface-error composition from Part~I.\\
\bottomrule
\end{tabularx}
\end{center}

The explicit axiom audit lists only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; there are no \texttt{sorry} proofs or user-declared axioms. Source hashes, commands and actual build logs accompany the release. This does not formalize Sobolev traces, moving geometry, the collar or lift construction, continuous time regularity, or the full PDE convergence proof. Nor does Lean certify the numerical solver.

The repository includes this manuscript, BibTeX records, numerical source and raw results, figure-generation scripts, the Lean project and pinned dependencies, local validation reports, a release manifest, and a frozen Part~I v0.3.2 companion. Reproduction commands write new output to \texttt{build/} instead of overwriting archived data. A clean-source paper build and citation-order audit are part of the package checks. GitHub Actions configuration is provided, but a hosted CI run is not claimed before uploading the repository.

The detailed AI-use and human-understanding declaration at the end of this manuscript applies to this work. The internal mathematical and implementation reviews are not external peer review.

\section*{AI use, human understanding, and verification limits}
The research direction, scope, and revision requests were provided by Sida He.
OpenAI ChatGPT/Codex agents generated most of the mathematical derivations,
manuscript text, numerical implementation, and Lean formalization, and performed
automated literature searches and internal checks. This work is therefore
disclosed as primarily AI-generated text, rather than merely language editing.

At the preparation date of this version, the author reports that he does not
understand the mathematical proofs and has not independently verified them.
The intended Hexagon disclosure is \emph{Human understanding: no parts}, with
respect to the proofs. No independent human expert verification or external
peer review of the proofs is claimed. Internal reviews by additional AI agents
do not constitute independent human mathematical review.

The Lean checks described above cover selected algebraic identities and
finite-step arguments only. They do not formalize the full PDE convergence
theorems or establish their analytic hypotheses. Numerical experiments are
implementation checks and illustrations, not proofs. The original proof source,
dependency pins, numerical results, and recorded build logs are retained in the
companion reproducibility material. This preparation revision does not claim a
new Lean compilation or a new numerical experiment. The manuscript is offered
for critical scrutiny; its correctness and novelty are not certified by these
disclosures or by repository acceptance.

\paragraph{Relationship to companion manuscripts.} The other parts of this series are Part~I \citep{parti2026}, and Part~III \citep{partiii2026}. They are cited as unpublished companion manuscripts; no public identifier or acceptance is claimed. Each part has its own hypotheses and scope. The series is not asserted to be a chain of special-case theorems.

\paragraph{Availability of reproducibility material.} A separate versioned package has been prepared with the Lean source, dependency lockfiles, numerical code, and archived results. No public repository URL or archive identifier has been assigned to that package at the preparation date of this manuscript. The mathematical source submitted to Hexagon does not itself contain the Lean project.

\end{document}